\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{microtype,xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Failure of the Li--Liu spectral hypothesis R under Dirichlet GRH},pdfauthor={Yilin Liu},pdfkeywords={Goldbach representations, primes in short intervals, Buchstab function, Dirichlet GRH}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\sg}{\mathfrak S}
\newcommand{\grh}{\mathrm{GRH}}
\newcommand{\ind}{\mathbf1}
\newcommand{\dd}{\,\mathrm d}
\allowdisplaybreaks[1]
\title{Failure of the Li--Liu spectral hypothesis R\\under Dirichlet GRH}
\author{Yilin Liu}
\date{21 November 2026}

\begin{document}
\makeatletter
\begin{center}
{\LARGE\bfseries\parbox{.99\linewidth}{\centering\@title}\par}
\vspace{.8em}
{\large\@author\par}
\vspace{.4em}
{\small\@date\par}
\end{center}
\makeatother

\begin{abstract}
Under Dirichlet GRH, the Li--Liu spectral hypothesis R fails. For every fixed \(D>0\) and \(0<\varepsilon<1\), each sufficiently large interval \([X,2X]\) contains at least \(X\exp(-(\log X)^\varepsilon)\) even integers \(N\) for which \(\sqrt N\,\|T_N\|>(\log N)^D\). We construct these integers unconditionally and use GRH only at the modulus \(N\) to obtain the norm bound. Each has at least \((\log N)^D\) representations as a sum of two distinct primes. The proof isolates a matrix entry in which the continuous model cancels and the two arithmetic terms have different Buchstab densities.
\end{abstract}

\section{Introduction}

Li and Liu~\cite{LL} attach a compact self-adjoint operator \(T_N\) to each even \(N>e^{10}\) satisfying \(\grh(N)\), the Riemann hypothesis for the primitive Dirichlet \(L\)-functions of conductor dividing \(N\), including the Riemann zeta function. Their hypothesis R places every zero of an auxiliary spectral product on the line \(\Re s=1/2\) for every sufficiently large such \(N\). By their Theorem~6.1, this is equivalent at \(N\) to
\begin{equation}\label{eq:R}
 \sqrt N\,\|T_N\|\le (\log N)^{3/2}\sqrt{\sg(N)},\qquad
 \sg(N)=2\prod_{p>2}\left(1-\frac{1}{(p-1)^2}\right)
              \prod_{\substack{p\mid N\\p>2}}\frac{p-1}{p-2}.
\end{equation}

\begin{theorem}\label{th:main}
Fix \(D>0\) and \(0<\varepsilon<1\). There exists \(C=C(D,\varepsilon)\) such that, for every sufficiently large \(X\), at least \(X\exp(-(\log X)^\varepsilon)\) even integers \(N\in[X,2X]\) have both of the following properties.
\begin{enumerate}
\item \(N\) has at least \((\log N)^D\) distinct representations \(N=p+q\) by primes \(p<q\) with \(p\le(\log N)^C\).
\item If \(\grh(N)\) holds, then \(\sqrt N\,\|T_N\|>(\log N)^D\).
\end{enumerate}
\end{theorem}

Since \(\sg(N)\ll N/\varphi(N)\ll\log\log N\), taking \(D=2\) contradicts \eqref{eq:R} under global Dirichlet GRH. The first conclusion holds unconditionally on the same set of moduli.

Maier's matrix method detects fluctuations of primes in short intervals~\cite{Maier}. Granville and Soundararajan developed the connection between intervals and progressions for general arithmetic sequences~\cite{GS}, and Pandey and Woo obtained related results for systems of prime linear forms~\cite{PW}. Here the shifts \(N-m\) and \(N+m\) occur in the same matrix entry. Their continuous contributions agree, while their progression averages sample Buchstab's function at two consecutive arguments.

\section{Two opposite shifts}

Write \(\Lambda\) for the von Mangoldt function. For a smooth real weight \(b\) supported in \((0,N/10)\), set
\[
 B_N(b)=\sum_{\substack{1\le m<N\\(m,N)=1}}\Lambda(m)b(m)
                         \{\Lambda(N-m)-\Lambda(N+m)\}.
\]
\begin{lemma}\label{lem:entry}
Assume \(\grh(N)\). Suppose \(1\le H\le M<N/20\) and \(b\) is supported in \([M,2M]\) and in an interval of length \(H\). If \(\|b\|_\infty+H\|b'\|_\infty\le1\), then
\[
                       |B_N(b)|\ll M\sqrt{N/H}\,\|T_N\|.
\]
\end{lemma}

\begin{proof}
Put \(\alpha=1/\log N\), \(\beta=1/8\). For \(f\in C_c^\infty(0,\infty)\) write \(\Phi_f(u)=\sqrt u\,f(u)\) and \(\widehat\Phi_f(s)=\int_0^\infty\Phi_f(u)u^{s-1}\dd u\). On the Hardy strip \(\alpha<\Re s<\beta\), let \(v_f\) represent the functional
\[
 h\longmapsto \frac{1}{2\pi i}\int_{(\sigma)}
                 N^s(1+s)\widehat\Phi_f(s)h(s)\dd s,\qquad
                 \alpha<\sigma\le1/9 .
\]
With arc length on the two boundary lines, the norm formula of \cite[Prop.~7.4]{LL} is
\begin{equation}\label{eq:norm}
 \|v_f\|^2=\frac1{2\pi}\int_0^\infty
   \frac{(Nu)^{2\alpha}|f(u)/2-uf'(u)|^2}{1+(Nu)^{-2(\beta-\alpha)}}\dd u .
\end{equation}
Indeed, writing \(h(s)=\int_{\mathbb R}e^{sx}A(x)\dd x\), the functional pairs \(A(x)\) with \((\Phi_f-u\Phi_f')(e^{-x}/N)\). Parseval on the two boundary lines gives \eqref{eq:norm} for these supports.

Take \(f(u)=b(Nu)\) and fix \(g\in C_c^\infty(4/5,6/5)\) equal to one on \([9/10,11/10]\). We claim that
\begin{equation}\label{eq:exact}
                         \langle T_Nv_g,v_f\rangle=-B_N(b)/N .
\end{equation}
To evaluate the entry, apply the two functionals to the reproducing kernel of \cite[Prop.~5.4]{LL}. The factors \(1+s\) cancel its denominators. In the character term, move each contour to real part one and expand the logarithmic derivatives. The odd characters are nonprincipal, and \(\grh(N)\) makes the shift pole-free. Mellin inversion gives \(N^{-1}f(m/N)g(n/N)\). Orthogonality on units gives the equal residue class with a plus sign and the opposite class with a minus sign. The supports select \(n=N+m\) and \(n=N-m\), respectively, and exclude the diagonal.

For the continuous term extend \(f,g\) by zero and put
\[
 J(y)=\int_0^\infty
 [f(u)g(u+y)+g(u)f(u+y)-f(u)g(y-u)]\dd u .
\]
The three beta integrals in the Li--Liu kernel give this expression under Mellin inversion \cite[Lemma~7.2]{LL}. For example, the first integral of the powers is
\(\int_0^\infty u^{-1/2-s}(u+y)^{-1/2-t}\dd u=y^{-s-t}\mathrm B(1/2-s,s+t)\).
Interchanging \(s,t\) gives the second, and integration over \(0<u<y\) gives the third. Also \(\int_0^\infty J(y)\dd y=0\), since the first two terms partition the double integral of \(f(u)g(v)\), which the third subtracts. The Mellin transform of \(J\) therefore cancels the pole at \(w=1\) of \(\sum_{k\ge1}\sg(kN)k^{-w}\). Moving the \(w=s+t\) contour to \(\Re w=3/2\) and expanding gives \(\sum_{k\ge1}\sg(kN)J(k)\). The tests are smooth with compact support, so the Mellin integrals converge absolutely on the shifted lines. Only \(k=1\) can contribute, and \(g(1+u)=g(1-u)=1\) on the support of \(f\). Thus \(J(1)=0\), proving \eqref{eq:exact}.

Finally \eqref{eq:norm} gives \(\|v_g\|\ll1\). The support of \(f\) has length at most \(H/N\), and there \(Nu\le2M\) and \(|uf'(u)|\le2M/H\). Hence \(\|v_f\|\ll M/\sqrt{NH}\). Apply Cauchy--Schwarz to \eqref{eq:exact}.
\end{proof}

\section{The progression average}

Put \(L=\log X\), \(d=\varepsilon/3\), \(z=L^d\), and \(P=\prod_{p\le z}p\). We use an even divisor \(Q\) of \(P\) with two properties. First, for an absolute \(c>0\),
\begin{equation}\label{eq:ap}
 \sum_{\substack{n\le y\\n\equiv r\bmod Q}}\Lambda(n)
   =\frac{y}{\varphi(Q)}+O(Xe^{-c\sqrt L})
 \qquad(X/2\le y\le3X,\ (r,Q)=1).
\end{equation}
Second, for fixed \(v>4\), \(c_0>0\), and \(W\in C_c^\infty(0,\infty)\),
\begin{equation}\label{eq:rough}
 \sum_{\substack{n\ge1\\(n,Q)=1}} W\!\left(\frac{n}{c_0z^v}\right)
 =\frac{c_0z^v}{\log z}\left(\omega(v)\int_0^\infty W(t)\dd t+o(1)\right),
 \qquad \frac{Q}{\varphi(Q)}\asymp\log z ,
\end{equation}
where \(\omega\) is Buchstab's function.

To choose \(Q\), use the exceptional prime of Ford, Green, Konyagin, Maynard and Tao~\cite[Cor.~6 and (7.2)]{FGKMT}. It is a number \(\ell\) equal to one or a prime \(\gg\log\log X\). Take \(Q=P/(P,\ell)\). Since \(\log Q\ll z=o(\sqrt L)\), their estimate (7.2) applies to each conductor \(r>1\) dividing \(Q\). Summing its primitive character bounds over \(r\mid Q\) costs at most \(Q/\varphi(Q)\ll\log z\), by \(\sum_{r\mid Q}\varphi(r)=Q\). Orthogonality and the ordinary prime number theorem give \eqref{eq:ap}, absorbing this factor in the exponential error. Passing from a primitive character to its induced character removes only prime powers above primes dividing \(Q\), of total weight \(O(\log Q\log X)\).

Mertens' theorem gives the product estimate in \eqref{eq:rough}. For \(Q=P\), the weighted estimate is partial summation from Buchstab's asymptotic~\cite[(1.3)]{Fan}. If a prime \(\ell\) is removed, write \(\Phi(Y,z)=\#\{1\le n\le Y:(n,P)=1\}\). For \(Y\asymp z^v\), the extra integers up to \(Y\) number at most
\[
    \sum_{j\ge1}\Phi(Y/\ell^j,z)
       \ll \frac{Y}{\ell\log z}+\sqrt Y=o(Y/\log z).
\]
For \(\ell^j\le\sqrt Y\) use Buchstab's bound \(\Phi(t,z)\ll t/\log z\) for \(t\ge z^2\), and sum the remaining geometric tail trivially. This proves \eqref{eq:rough}.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Choose a fixed \(u>4\) so large that
\begin{equation}\label{eq:choice}
       \omega(u)>\omega(u+1),\qquad d(u/2-1)>D+2 .
\end{equation}
Such \(u\) occur arbitrarily far out. If \(\omega(t)\le\omega(t+1)\) eventually, the equation \(t\omega'(t)=\omega(t-1)-\omega(t)\) makes \(\omega\) nonincreasing on a tail. It must then be constant there. The same equation propagates a constant tail backwards to \((1,2)\), where \(\omega(t)=1/t\).

Set \(H=z^u\) and \(M=zH\). Fix nonnegative \(w,v\in C_c^\infty(1,2)\) of integral one. For each integer \(a\) put
\[
 b_a(m)=w(m/M)v((m-a)/H),\qquad
 S_a=\sum_{m\ {\rm odd}}\Lambda(m)b_a(m)
        \{\ind_{(a-m,Q)=1}-\ind_{(a+m,Q)=1}\}.
\]
Summing the first term over \(a\) separates the \(m\)-sum from the sum over \(h=m-a\). The prime number theorem and \eqref{eq:rough} at \(H\) give
\((MH/\log z)(\omega(u)+o(1))\). For the second term put \(t=a+m\). Uniformly on its support \(2M-2H\le t\le4M\),
\[
 \sum_{m\ {\rm odd}}\Lambda(m)w(m/M)v((2m-t)/H)
                 =\frac H2w(t/(2M))+o(H).
\]
Indeed \(H=M^{u/(u+1)}>M^{4/5}\). Huxley's prime number theorem in short intervals~\cite{Huxley} gives
\(\psi(y+s)-\psi(y)=s+o(H)\) uniformly for \(y\asymp M\), \(0\le s\le2H\): use his asymptotic for \(s\ge M^{2/3}\) and the trivial bound below \(M^{2/3}\). Partial summation against the smooth weight gives the formula, since \(H/M\to0\) and the powers of two cost \(O(\log M)\).
There are \(O(M/\log z)\) admissible \(t\) by \eqref{eq:rough}. Summing over \((t,Q)=1\) and applying \eqref{eq:rough} at \(2M\) gives the second term \((MH/\log z)(\omega(u+1)+o(1))\). Thus
\[
       \sum_a S_a=\frac{MH}{\log z}
                      \{\omega(u)-\omega(u+1)+o(1)\}.
\]
Only \(O(M)\) values of \(a\) occur, and odd \(a\) contribute zero because \(2\mid Q\). Fix an even \(a\) with \(S_a\gg H/\log z\).

Let \(\mathcal A=\{N\in[X,2X]:N\equiv a\bmod Q\}\), so \(K=|\mathcal A|=X/Q+O(1)\). For odd \(m=p^j\) in the support of \(b_a\), \eqref{eq:ap} gives
\[
 \sum_{\substack{N\in\mathcal A\\(m,N)=1}}\Lambda(N\pm m)
       =\frac{X}{\varphi(Q)}\ind_{(a\pm m,Q)=1}+O(Xe^{-c\sqrt L}).
\]
In a nonunit class every nonzero term is a power of a single prime dividing \((a\pm m,Q)\). Terms removed by \(p\mid N\) are powers of \(p\). Each costs \(O(\log X)\) in total. Since \(\sum_m\Lambda(m)b_a(m)\ll H\) by the short-interval estimate, we obtain
\[
 \frac1K\sum_{N\in\mathcal A} B_N(b_a)
     =\frac{X}{K\varphi(Q)} S_a+o(H)\gg H .
\]
Here \(Qe^{-c\sqrt L}=o(1)\). Pointwise \(|B_N(b_a)|\ll H\log X\), so \(B_N(b_a)\gg H\) for \(\gg X/(Q\log X)\) members of \(\mathcal A\), with a fixed positive lower-bound constant.

Discard any such \(N\) within \(2M\) of a proper prime power in \([X/2,3X]\). This removes \(O(M\sqrt X\log X)\) integers. Since \(\log Q\ll L^d\) and \(d<\varepsilon\), at least \(X\exp(-L^\varepsilon)\) moduli remain. For each of them the sum with \(\Lambda(N-m)\) alone has weight \(\gg H\) and every positive term has \(N-m\) prime. Proper prime powers \(m\le2M\) contribute \(O(\sqrt M\log^2(2M)\log X)=o(H)\) by \eqref{eq:choice}. Each remaining pair contributes \(O(\log(2M)\log X)\), so there are at least \((\log N)^D\) distinct prime pairs with smaller prime at most \(2M\le(\log N)^{d(u+1)+1}\).

Finally \(\|b_a\|_\infty+H\|b_a'\|_\infty\ll1\) uniformly in \(a,X\). At each of these moduli satisfying \(\grh(N)\), Lemma~\ref{lem:entry} and \eqref{eq:choice} give
\[
   \sqrt N\,\|T_N\|\gg \frac{H^{3/2}}{M}
           =(\log X)^{d(u/2-1)}>(\log N)^D .
\]
\end{proof}

\par\medskip\noindent\textbf{Acknowledgment.}\enspace
The author used OpenAI's GPT-6.2 Astra to formulate the results, develop and review the proofs, and draft the manuscript.

\end{document}